\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\eps}{\varepsilon}

\title{Hard Instances for Gap-Dependent Regret\\ under a Fixed Batch Structure:\\ Lower Bounds with Exponent Approaching $2$ in the Hardness}
\hypersetup{pdftitle={Hard Instances for Gap-Dependent Regret under a Fixed Batch Structure},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In stochastic multi-armed bandits with a batch structure fixed in advance, the learner commits to one distribution over arms inside each batch and sees the feedback only when the batch ends. The hardness $\alpha$ of the batch structure is the largest ratio of a batch length to the number of rounds before it. For gap-dependent regret, with $\Sigma=\sum_{i:\Delta_i>0}\Delta_i^{-1}$ the sum of inverse gaps, an upper bound of order $\alpha^2 \log(NT)\Sigma$ and a lower bound of order $\alpha^{3/2}\Sigma$ were known (previous best bound), and the exponent of $\alpha$ was left open. For every number $L \ge 2$ of hidden levels and every $\theta \in (0,1/2]$ we construct a family of instances, with batch structures of hardness $\alpha$, on which every randomized algorithm has expected regret at least $c\,\alpha^{e}\,\Sigma$ with $e = 2 - 2^{-L}(1+\theta)$, where $c$ and the range of $\alpha$ depend on $L$ and $\theta$ only. Hence the exponent $2-\eta$ is reached for every $\eta>0$. Making the dependence on $L$ explicit and letting $L$ grow like $\log\ln\alpha$, we obtain for every large real $\alpha$ a batch structure of hardness between $\alpha/2$ and $\alpha$, with $N\le\alpha^{L}$ arms and $T\le 2\alpha^{2L}$ rounds, and instances on which every randomized algorithm has regret at least $c\,\alpha^{2}\,\Sigma\,(\log_2\ln\alpha)^{-3}$ for an absolute constant $c>0$, which is within a factor $(\log\alpha)(\log\log\alpha)^{O(1)}$ of the upper bound on this family. Replacing the last pair of arms by $M$ near-tied arms adds a factor $\sqrt{\ln M}$ to the lower bound, so that the regret is at least $\alpha^2\sqrt{\log(NT)}\,\Sigma$ divided by a power of $\log\log\alpha$ on suitable structures, and no bound of the form $O(\alpha^2\Sigma+\Sigma\log(NT))$ can hold uniformly over $N$, $T$ and batch structures. For known $H\ge\max\{N,\Sigma\}$ and a unique best arm we also give an algorithm that, on structures with few long batches, has regret $O\big((\alpha^2\sqrt{\log(NT)\log(\alpha\log(NT))}+\alpha\log(NT))H\big)$, in place of the product $\alpha^2\log(NT)$ of the upper bound. The statements concern one batch structure for each $\alpha$ and a family of instances; they are not statements about the minimax regret over all instances or over all batch structures.
\end{abstract}

\section{Introduction}

In the batched bandit problem the learner interacts with $N$ arms over $T$ rounds, but may change its sampling rule only at the end of a batch. We consider the setting of~[1], in which the batch lengths $b_1,\dots,b_B$ are fixed in advance and known, and inside each batch the learner uses one distribution over arms. The structure of the batches is captured by
\[
\alpha \;=\; \max_{j}\ \frac{b_j}{t_{j-1}},\qquad t_j = b_1+\dots+b_j,\quad t_0=1,
\]
the largest mismatch between a batch length and the evidence available before it. With $\Sigma = \sum_{i:\Delta_i>0}\Delta_i^{-1}$, the paper~[1] gives for gap-dependent regret an algorithm with expected regret $O(\min\{T,\alpha^2\log(NT)\,\Sigma\})$, and lower bounds $\Omega(\alpha\,\Sigma)$ and $\Omega(\alpha^{3/2}\Sigma)$, the latter on a single hard instance family in which $\alpha=\Theta(N)$. Closing the gap between the exponents $3/2$ and $2$ is stated as an open question in~[1]. For the gap-independent regret the exponents match.

\paragraph{Contributions.}
We give hard instance families with $L\ge 2$ hidden levels and lower bounds of exponent $2-2^{-L}(1+\theta)$, for every $\theta\in(0,1/2]$ (Theorem~\ref{thm:main}). For $L=1$ the construction is the one of~[1] and gives $3/2$. Table~\ref{tab:exp} lists the first exponents. With all constants explicit and $L$ growing with $\alpha$ the lower bound becomes $\alpha^2\Sigma(\log_2\ln\alpha)^{-3}$ for every large real $\alpha$ (Theorem~\ref{thm:grow} and Corollary~\ref{cor:grow}). Two ingredients go beyond the single hidden level of~[1]. First, the arms are nested in $L$ levels, one level becoming only borderline separated from the deeper ones after each batch; the allocation of every batch is controlled by a swap argument in which only two likelihood factors change. Second, a prelude of batches that are shorter than the number of arms, each at most $\alpha$ times the previous one, raises the batch scale before the first batch that covers all arms, without revealing the hidden pair; without the prelude the first batch has length at most $\alpha$, and the exponents obtainable from nested levels stop at $13/7$ (we do not prove this here; it comes from a linear program in the exponents). Section~\ref{sec:near} replaces the pair at the bottom by $M$ near-tied arms and gains a factor $\sqrt{\ln M}$ (Theorem~\ref{thm:near}, Corollary~\ref{cor:near}). Section~\ref{sec:upper} gives an upper bound for known $H\ge\max\{N,\Sigma\}$ and a unique best arm in which the product $\alpha^2\log(NT)$ is replaced, on structures with few long batches, by $\alpha^2\sqrt{\log(NT)\log(\alpha\log(NT))}$ (Theorem~\ref{thm:upper}).

\begin{table}[h]
\centering
\begin{tabular}{lll}
\toprule
Hidden levels $L$ & Previous best bound & This paper (exponent $e$)\\
\midrule
$1$ & $3/2$ \,[1] & $3/2$ (as in [1])\\
$2$ & $3/2$ \,[1] & $7/4-\theta/4$\\
$3$ & $3/2$ \,[1] & $15/8-\theta/8$\\
$4$ & $3/2$ \,[1] & $31/16-\theta/16$\\
$L$ & $3/2$ \,[1] & $2-2^{-L}(1+\theta)$\\
\bottomrule
\end{tabular}
\caption{Exponent $e$ in the lower bound $\Omega(\alpha^{e}\Sigma)$. The upper bound of~[1] has exponent $2$.}
\label{tab:exp}
\end{table}

\section{Setting}

There are $N$ arms with Bernoulli rewards. The batch lengths are fixed and known. Before batch $j$ the learner fixes an \emph{allocation}, a vector of pull counts with sum $b_j$, which may depend on the feedback of batches $1,\dots,j-1$ and on internal randomness; the rewards of all pulls of batch $j$ are revealed after the batch. A randomized algorithm is a mixture of deterministic ones, so by Yao's principle it suffices to bound the expected regret of every deterministic algorithm on a prior over instances. The regret is $\sum_t (\mu^*-\mu_{a_t})$ and $\Sigma(\nu)=\sum_{\Delta_i>0}\Delta_i^{-1}$.

\section{The result}

Fix an integer $L\ge 2$ and a rational $\theta\in(0,1/2]$. For $l=0,\dots,L$ put
\[
\delta_l = l-1+2^{-l}-\theta\,(1-2^{-l}),\qquad \sigma=\delta_L,\qquad \nu_l=\sigma-\delta_l\ (\text{so }\nu_L=0),
\]
\[
\beta_1=\sigma-\theta,\qquad \beta_j=\beta_1+j-1\quad(j=1,\dots,L+2).
\]
Let $q$ be a positive integer with $q\delta_l, q\nu_l, q\beta_1,q\theta\in\mathbb{Z}$, and for an integer $m$ let $\alpha=m^{q}$.

\paragraph{Batches.} With $k=\lfloor\beta_1\rfloor$, there are $k$ prelude batches of lengths $c_i=m^{qi}$ ($i=1,\dots,k$), followed by batches of lengths $b_j=m^{q\beta_j}$, $j=1,\dots,L+2$.

\paragraph{Arms.} There are $N=n_0=m^{q\nu_0}$ arms, and $n_l=m^{q\nu_l}$ for $1\le l\le L-1$, $n_L=2$. A uniformly random chain $[N]=K_0\supset K_1\supset\dots\supset K_L$ with $|K_l|=n_l$, a uniformly random ordered pair $(u,v)$ in $K_L$, and an independent uniform sign $S\in\{\pm1\}$ are drawn. Level $l$ is $K_l\setminus K_{l+1}$ ($0\le l\le L-1$). Arms of level $0$ always give reward $0$. Arms of level $l$, $1\le l\le L-1$, are Bernoulli$(1/2-\kappa_l)$ with $\kappa_l=\eps\, m^{-q\delta_l}/\sqrt{\Gamma}$ and $\eps=1/4$, where $\Gamma=4000\Lambda L^2$ is a constant depending on $L$ only ($\Lambda$ is defined in Lemma~\ref{lem:lr}). Arm $u$ is Bernoulli$(1/2+S\delta)$ and arm $v$ is Bernoulli$(1/2-S\delta)$ with $\delta=c\,m^{-q\sigma}$, where the constant $c>0$ is fixed in Section~\ref{sec:final}.

\begin{theorem}\label{thm:main}
For every integer $L\ge2$ and every rational $\theta\in(0,1/2]$ there are an integer $q$ and constants $m_0,c,C_0>0$, depending on $L$ and $\theta$ only, such that for every integer $m\ge m_0$, with $\alpha=m^{q}$:
\begin{enumerate}
\item[(a)] the hardness of the batch structure is exactly $\alpha$, and $N$ and $T$ are polynomial in $\alpha$;
\item[(b)] every instance in the support of the prior has $\Sigma\le C_0\, m^{q\sigma}$;
\item[(c)] every randomized algorithm has expected regret at least $c\, m^{q(L+1-\theta)}$ on the random instance.
\end{enumerate}
Consequently, for every randomized algorithm there is an instance in the support whose regret is at least $c'\,\alpha^{e}\,\Sigma$ with $e=2-2^{-L}(1+\theta)$, where $c'>0$ depends on $L$ and $\theta$ only.
\end{theorem}

\begin{corollary}\label{cor:eta}
For every $\eta>0$ take $L$ as the smallest integer $\ge2$ with $\tfrac32 2^{-L}\le\eta$ and $\theta=1/2$. There are $q$, $m_0$ and $c'>0$, depending on $\eta$ only, such that for all $m\ge m_0$ and $\alpha=m^q$, for every randomized algorithm some instance of the family of Theorem~\ref{thm:main} has regret at least $c'\,\alpha^{2-\eta}\Sigma$. On this family the worst-case regret therefore lies, for these $\alpha$, between $c'\alpha^{2-\eta}\Sigma$ and $O(\alpha^2\log(NT)\Sigma)$ with $\log(NT)=O(\log\alpha)$.
\end{corollary}

\begin{remark}
(i) The statement is about the family: it does not say that $\alpha^{2}\Sigma$ is the minimax regret over all instances, and for $L$ growing with $\alpha$ see Section~\ref{sec:grow}. (ii) For $\theta=0$ the exponents $7/4,15/8,\dots$ are approached but not attained (condition $\beta_1<\nu_0$ fails). (iii) For $L=2$ and $\theta=1/16$: $q=64$, batches $m^{64},m^{73},m^{137},m^{201},m^{265}$, $n_0=m^{77}$, $n_1=m^{47}$, $\kappa_1=\eps m^{-30}/\sqrt{\Gamma}$, $\delta=c\,m^{-77}$, $\Sigma=\Theta(m^{77})$, regret $c\,m^{188}$, exponent $111/64$.
\end{remark}

\section{Numbers}\label{sec:numbers}

\paragraph{Resolution identity.} For $2\le j\le L+1$,
\begin{equation}\label{eq:C2}
b_j/n_{j-2}=m^{2q\delta_{j-1}},
\end{equation}
because $\beta_j-\nu_{j-2}=j-1-\theta+\delta_{j-2}=2\delta_{j-1}$ by the definition of $\delta$. So level $j-1$ is borderline separated after batch $j$: $\kappa_{j-1}^2\, m^{2q\delta_{j-1}}=\eps^2/\Gamma$. Also $\delta_{l+1}-\delta_l=1-(1+\theta)2^{-l-1}\ge 1/4$, hence $n_{l+1}\le n_l/4$ for large $m$, $\delta_1=(1-\theta)/2>0$, and $\kappa_{L-1}\ge\delta$ for large $m$ because $\delta_{L-1}<\delta_L$.

\paragraph{Hardness.} With $k=\lfloor\beta_1\rfloor\le\beta_1$: $c_1/t_0=m^q$; $c_{i+1}/(c_1+\dots+c_i)\le m^q$; $b_1/(c_1+\dots+c_k)\le m^{q(\beta_1-k)}\le m^{q}$ (if $k=0$, then $b_1/t_0=m^{q\beta_1}\le m^q$); and $b_{j+1}/t_j<b_{j+1}/b_j=m^{q}$. If $k=0$ then $t_1=b_1$ and $b_2/t_1=m^q$. So the hardness is exactly $\alpha$. This is part (a).

\paragraph{The sum of inverse gaps.} A level $0$ arm has gap $1/2+\delta$, giving at most $2n_0=2m^{q\sigma}$ in total. A level $l$ arm, $1\le l\le L-1$, has gap $\kappa_l+\delta\ge\kappa_l$, giving at most $n_l/\kappa_l\le m^{q(\nu_l+\delta_l)}\sqrt{\Gamma}/\eps=m^{q\sigma}\sqrt{\Gamma}/\eps$. The second arm of the pair has gap $2\delta$: $1/(2\delta)=m^{q\sigma}/(2c)$. Hence $\Sigma\le C_0 m^{q\sigma}$ with $C_0=2+(L-1)\sqrt{\Gamma}/\eps+1/(2c)$, for $m\ge3$. This is part (b).

\paragraph{The regret scale.} $\delta\, b_{L+2}=c\,m^{q(\beta_1+L+1-\sigma)}=c\,m^{q(L+1-\theta)}$, and
$(L+1-\theta)-\sigma=2-2^{-L}(1+\theta)=e$. The number of pulls before the first level batch is $P_0=c_1+\dots+c_k+b_1\le 3b_1=3N m^{-q\theta}$, since the prelude lengths grow by a factor at least $m^q\ge2$ and $m^{qk}\le b_1$.

\section{Touched arms and swaps}

By Yao's principle fix a deterministic algorithm; the randomness of draws inside a batch is part of the internal randomness. Let $h_r$ be the feedback of the first $r$ batches, where ``batch $1$'' means the prelude and the seed batch $b_1$ together. The allocation $q^{(j)}$ is a function of $h_{j-1}$. For an instance $I=(\text{chain},(u,v),S)$ the probability of a history $h$ is $P_I(h)=\prod_{a}\ell_a(h;\mathrm{role}_I(a))$, where $\ell_a(h;\mathrm{role})=p^{k}(1-p)^{s-k}$ for an arm $a$ with $s$ pulls, $k$ ones and mean $p$ of the role; allocations cancel in ratios. The prior is invariant under all permutations of the arm names. Write $P(E,h)$ for the joint probability of an event $E$ and the history $h$.

\begin{lemma}[Touched arms]\label{lem:touched}
An arm is \emph{touched} if it is pulled in the prelude or the seed batch. For $x=m^{-q\theta}$ and large $m$, $\E|\text{touched}\cap\text{level }l|\le 4x\,n_l$ for every $l$, and $\Pr(u\text{ or }v\text{ is touched})\le 8x$, also against adaptive allocations in the prelude.
\end{lemma}

\begin{proof}
Untouched arms are exchangeable given the history: exchanging the names of two of them preserves the prior and the likelihood, as neither carries data. Hence each fresh pull lands in a given role with probability at most (number of arms of the role)$/(N-P_0)$. Re-pulls concern already touched arms. Summing over at most $P_0\le3Nx$ pulls gives $\E|\text{touched}\cap\text{level }l|\le P_0n_l/(N-P_0)\le4xn_l$ and the bound for the pair (two arms).
\end{proof}

\begin{lemma}[Swap]\label{lem:swap}
Fix a batch index $j\ge2$, $J=j-2$, an arm $i$, a role set $A$ (a level $l\ge J$ or the pair) and a history $h$. Call arms good according to a rule depending on $h$ only. Let $I$ be an instance in which $i\in A$ and $w$ is an arm of level $J$, and let $I'$ be $I$ with the roles of $i$ and $w$ exchanged ($w$ takes the role of $i$, including the sign position). Then the prior probabilities of $I$ and $I'$ are equal, the map $(I,w)\mapsto(I',i)$ is at most $|A|$-to-one, and
\[
\frac{P_I(h)}{P_{I'}(h)}=\frac{\ell_i(h;A)}{\ell_i(h;J)}\cdot\frac{\ell_w(h;J)}{\ell_w(h;A)}.
\]
If for good arms the logarithm of each likelihood ratio between roles of $A$ and level $J$ is at most $\Lambda_0$ in absolute value, then $P_I(h)\le\Lambda P_{I'}(h)$ with $\Lambda=e^{2\Lambda_0}$ whenever $i$ and $w$ are good, and with $X=X(I)$ the number of good arms of level $J$,
\begin{equation}\label{eq:S}
\frac{n_J}{4}\,P(i\in A,\ i\text{ good},\ X\ge n_J/4,\ h)\ \le\ \Lambda\,|A|\,P(i\in\text{level }J,\ h).
\end{equation}
\end{lemma}

\begin{proof}
All arms other than $i,w$ keep their role, so only two likelihood factors change. Summing the inequality $P_I(h)\le\Lambda P_{I'}(h)$ over the pairs $(I,w)$ with $i\in A(I)$ good, $X(I)\ge n_J/4$ and $w$ good of level $J$ gives at least $n_J/4$ terms per instance $I$ on the left. On the right, the instance $I'$ has $i$ in level $J$, and the pair $(I,w)$ is recovered from $(I',i)$ up to the choice of $w$ among the arms of $A(I')$, at most $|A|$ choices.
\end{proof}

\section{Good arms}\label{sec:good}

For $3\le j\le L+1$ let $J=j-2$ and $S_j=\Gamma\,m^{2q\delta_J}$; by~\eqref{eq:C2} this equals $\Gamma\,b_{j-1}/n_{j-3}$. Fix a constant $\rho'\in(0,1)$ below. An arm is \emph{good$_j$} if its number $s$ of pulls before batch $j$ satisfies $s\le S_j$ and its number $k$ of ones satisfies $|k-s/2|\le Y_j:=S_j\kappa_J+\sqrt{S_j\ln(2/\rho')/2}$. An arm is good$_2$ if it is untouched.

\begin{lemma}[Likelihood ratios]\label{lem:lr}
(i) For a good$_j$ arm and two roles among the pair and the levels $\ge J$, the log-likelihood ratio is at most $\Lambda_0=\tfrac83\eps^2+16(\eps^2+\eps\sqrt{\ln(2/\rho')/2})$ in absolute value; put $\Lambda=e^{2\Lambda_0}$. At stage $2$ the ratio is exactly $1$. (ii) An arm of level $\ge J$ or a pair arm that is not irregular, i.e. satisfies the condition on $k$ whenever $s\le S_j$, fails it with probability at most $\rho'$.
\end{lemma}

\begin{proof}
(i) Let the two roles have means $1/2-a$ and $1/2-b$ with $|a|,|b|\le\kappa_J\le1/4$, and write $k=s/2+y$. Then
\[
\ln\frac{\ell(p_1)}{\ell(p_2)}=\frac s2\ln\frac{1/4-a^2}{1/4-b^2}+y\Big[\ln\frac{1/2-a}{1/2-b}-\ln\frac{1/2+a}{1/2+b}\Big].
\]
Since $1/4-a^2\ge3/16$ the first term is at most $\tfrac83s\kappa_J^2$ in absolute value, and each logarithm in the bracket is at most $4|a-b|\le8\kappa_J$, so the second term is at most $16\kappa_J|y|$. With $s\le S_j$, $|y|\le Y_j$, $S_j\kappa_J^2=\eps^2$ and $\kappa_J\sqrt{S_j}=\eps$ we get $\kappa_JY_j=\eps^2+\eps\sqrt{\ln(2/\rho')/2}$ and the bound. At stage $2$ both arms are untouched and carry no data. (ii) The rewards of an arm form an i.i.d.\ sequence, revealed in the order of the pulls whatever the allocation. By Hoeffding's maximal inequality [3], $\Pr(\max_{s\le S_j}|k_s-\E k_s|>\sqrt{S_j\ln(2/\rho')/2})\le\rho'$.
\end{proof}

\section{Few bad arms}\label{sec:bad}

For $2\le r\le L+1$ let $X_r$ be the number of good$_r$ arms of level $r-2$; this level has at least $3n_{r-2}/4$ arms. Let $D_j=\bigcap_{2\le r<j}\{X_r\ge n_{r-2}/4\}$ ($D_2$ is the whole space), $x=m^{-q\theta}$ and $\rho'=1/(500L^2)$. For $3\le i\le L+1$ an arm is \emph{heavy$_i$} if its number of pulls before batch $i$ exceeds $S_i$ and \emph{irregular$_i$} if it has at most $S_i$ pulls but violates the condition on $k$. Let $\mathrm{bad}_r$ be the set of arms that are not good$_r$.

\begin{lemma}[Heavy arms]\label{lem:heavy}
For $3\le i\le L+1$ and every level $l\ge i-2$,
\[
\E\big[\#\{a\in\text{level }l:\ a\text{ heavy}_i,\ a\text{ good}_{i-1}\};\ X_{i-1}\ge n_{i-3}/4\big]\le\frac{8\Lambda n_l}{\Gamma},
\]
and the same expectation for $a\in\{u,v\}$ is at most $16\Lambda/\Gamma$.
\end{lemma}

\begin{proof}
The indicator $F_a=\mathbf 1\{a\text{ heavy}_i\}$ is a function of $h_{i-2}$, since the allocation of batch $i-1$ is, and the total number of pulls up to batch $i-1$ is at most $2b_{i-1}$ (the prelude and first batch have at most $P_0\le3b_1\le b_2$ pulls and the later batches grow by the factor $m^q\ge3$), so $\sum_aF_a\le2b_{i-1}/S_i=2n_{i-3}/\Gamma$. Apply~\eqref{eq:S} at stage $i-1$ ($J=i-3$, $A=$ level $l$ or the pair, good$_{i-1}$ arms): for every arm $a$ and history $h=h_{i-2}$, $P(a\in A,\ a\text{ good}_{i-1},\ X_{i-1}\ge n_J/4,\ h)\le(4\Lambda|A|/n_J)P(h)$. Multiplying by $F_a(h)$ and summing over $a$ and $h$ gives at most $(4\Lambda|A|/n_J)(2n_J/\Gamma)=8\Lambda|A|/\Gamma$. For $i=3$ the arms are good$_2$ if untouched and the ratio is exactly $1$.
\end{proof}

\begin{lemma}[Bad arms]\label{lem:bad}
Put $\eps_r=8x+2(r-2)(\rho'+8\Lambda/\Gamma)$. For every level $l\ge r-2$, $\E[\#(\mathrm{bad}_r\cap\text{level }l);D_r]\le\eps_rn_l$, and $\Pr(u\text{ or }v\in\mathrm{bad}_r;\ D_r)\le\eps_r$.
\end{lemma}

\begin{proof}
An arm that is bad$_i$ is bad$_{i-1}$, or good$_{i-1}$ and heavy$_i$ or irregular$_i$. By induction from $\mathrm{bad}_2=$ touched, $\mathrm{bad}_r\subset\text{touched}\cup\bigcup_{i=3}^r(\text{irregular}_i\cup(\text{heavy}_i\cap\text{good}_{i-1}))$. Touched arms are bounded by Lemma~\ref{lem:touched}. For arms of level $\ge i-2$ and the pair, an irregular$_i$ arm lies in the event $\max_{s\le S_i}|k_s-\E k_s|>\sqrt{S_i\ln(2/\rho')/2}$ of its own reward sequence, which has probability at most $\rho'$ by Hoeffding's maximal inequality [3]. Heavy arms are bounded by Lemma~\ref{lem:heavy} for $i=3,\dots,r$: the event $\{X_{i-1}\ge n_{i-3}/4\}$ contains $D_r$, and enlarging the event only enlarges the expectation of a non-negative variable. No information on earlier bad sets enters.
\end{proof}

\begin{lemma}[First hit]\label{lem:first}
For $2\le r\le L+1$, $\Pr(D_r\cap\{X_r<n_{r-2}/4\})\le2\eps_r$. Hence $\Pr(D_{L+2}^c)\le\pi:=2\sum_{r=2}^{L+1}\eps_r\le2L\eps_{L+1}$. Moreover $\Pr(u\text{ or }v\in\mathrm{bad}_j\text{ for some }j\le L+1;\ D_{L+2})\le\eps_{L+1}$.
\end{lemma}

\begin{proof}
$X_r<n_{r-2}/4$ forces $|\mathrm{bad}_r\cap\text{level }r-2|>n_{r-2}/2$, so by Markov's inequality and Lemma~\ref{lem:bad} with $l=r-2$ the probability is at most $2\eps_r$. Since $D_r\setminus D_{r+1}=D_r\cap\{X_r<n_{r-2}/4\}$, the complement of $D_{L+2}$ is the union of these events for $r=2,\dots,L+1$. The last claim is Lemma~\ref{lem:bad} for the pair, since $\mathrm{bad}_j$ is contained in the union displayed above with $r=L+1$.
\end{proof}

Assume $x\le1/(4800L)$ and recall $\Gamma=4000\Lambda L^2$. Then $(2L+1)\eps_{L+1}\le3L\big(8x+2L(\rho'+8\Lambda/\Gamma)\big)=24Lx+6L^2\rho'+48L^2\Lambda/\Gamma\le0.005+0.012+0.012\le0.03$.

\section{Pulls on the pair}

\begin{lemma}\label{lem:pair}
For $2\le j\le L+1$, $J=j-2$, and every $M\ge1$,
\[
\Pr\big(q_u^{(j)}+q_v^{(j)}>M\,b_j/n_{J},\ u,v\text{ good}_j,\ X_j\ge n_J/4\big)\le 8\Lambda/M .
\]
\end{lemma}

\begin{proof}
By~\eqref{eq:S} with $A=$ pair ($|A|=2$), for each arm $i$ and history $h$: $P(i\in\text{pair},\ i\text{ good}_j,\ X_j\ge n_J/4,\ h)\le(8\Lambda/n_J)P(h)$. Multiplying by $q_i^{(j)}(h)$ and summing over $i$ and $h$ gives $\E[(q_u^{(j)}+q_v^{(j)})\mathbf 1\{u,v\text{ good}_j,\ X_j\ge n_J/4\}]\le8\Lambda b_j/n_J$. Markov's inequality gives the claim.
\end{proof}

\section{The final batch}\label{sec:final}

Let $T$ be the number of pulls on $\{u,v\}$ in batches $1,\dots,L+1$ (the first batch includes the prelude and has at most $P_0$ pulls of the pair) and $M=200\Lambda L$, $T_0=M\sum_{j=2}^{L+1}b_j/n_{j-2}$. By~\eqref{eq:C2}, $b_j/n_{j-2}=m^{2q\delta_{j-1}}$, which grows by a factor at least $m^{q/2}\ge2$ with $j$, so $T_0\le2M\,m^{2q\sigma}$. On $D_{L+2}$, if $u,v$ are good$_j$ for all $2\le j\le L+1$ (then the pair is untouched) and $q_u^{(j)}+q_v^{(j)}\le Mb_j/n_{j-2}$ for all $j$, then $T\le T_0$. By Lemmas~\ref{lem:first} and~\ref{lem:pair} and a union bound over the $L$ batches, with $L\cdot8\Lambda/M=0.04$,
\[
\Pr(T>T_0)\le\pi+\eps_{L+1}+0.04\le(2L+1)\eps_{L+1}+0.04\le0.07\le0.1 .
\]
Fix $c=(32M)^{-1/2}$, so $\delta=c\,m^{-q\sigma}$ and $\delta^2T_0\le2Mc^2\le1/16$.

Let $Z$ be the history stopped before the first batch whose allocation would push the cumulative number of pulls on $\{u,v\}$ above $T_0'=T_0+P_0$. For fixed chain and pair this is a stopping time (a batch allocation is a function of the earlier history, and batch $1$ has at most $P_0$ pulls of the pair), and $B=\{T\le T_0'\}\supset\{T\le T_0\}$ is the event that no stop occurs through batch $L+1$. Let $P^\pm$ be the laws of $Z$ given $S=\pm1$ for fixed chain and $(u,v)$. By the chain rule, $\mathrm{KL}(P^+\|P^-)\le T_0\cdot 2\delta\ln\frac{1+2\delta}{1-2\delta}\le9\delta^2(T_0+P_0)\le1$ (the term $\delta^2P_0\le3\delta^2b_1$ is negligible).

Let $\phi=+$ if the allocation $c^{(L+2)}$ of the last batch satisfies $c_u\ge c_v$; this is a function of $h_{L+1}$, hence of $Z$ on $B$. Put $\tilde\phi=\phi$ on $B$ and $\tilde\phi=+$ off $B$. By the Bretagnolle-Huber inequality [2],
\[
P^+(\tilde\phi=-)+P^-(\tilde\phi=+)\ge\tfrac12e^{-\mathrm{KL}}\ge\tfrac1{2e},
\]
so $P^+(B,\phi=-)+P^-(B,\phi=+)\ge\tfrac1{2e}-P^-(B^c)$. The conditional law of the instance given $S=+$ and given $S=-$ assigns the same probability to $B^c$, since exchanging the names of $u$ and $v$ maps one to the other. Averaging over the chain and the pair, the probability that $\phi$ is wrong and $B$ holds is at least $\frac1{4e}-\frac12\Pr(B^c)\ge0.092-0.05>0.04$.

If $\phi$ is wrong, the best arm receives at most half of the last batch (if $S=-$, arm $v$ is best, and $\phi=+$ means $c_u\ge c_v$ and $c_u+c_v\le b_{L+2}$). Every other arm has gap at least $2\delta$: the other pair arm has gap $2\delta$, level arms $\kappa_l+\delta\ge2\delta$, level $0$ arms $1/2$. So the regret of the last batch is at least $\frac{b_{L+2}}2\cdot2\delta=\delta b_{L+2}$. The regret of the earlier batches is non-negative, so
\[
\E[\text{Regret}]\ge0.04\,\delta\,b_{L+2}=0.04\,c\,m^{q(L+1-\theta)}.
\]
This is part (c) with $c_*=0.04c$. The consequence of the theorem follows from (a), (b), (c) and Section~\ref{sec:numbers}: $m^{q(L+1-\theta)}/(C_0m^{q\sigma})=m^{qe}/C_0=\alpha^{e}/C_0$. For the corollary, $2^{-L}(1+\tfrac12)\le\eta$ gives $e\ge2-\eta$ for $\theta=1/2$. \hfill$\square$

\section{\texorpdfstring{$L$}{L} growing with \texorpdfstring{$\alpha$}{alpha}}\label{sec:grow}

Take $\theta=1/2$, so that $\delta_l=l-\tfrac32+\tfrac32 2^{-l}$, $\sigma=L-\tfrac32+\tfrac32 2^{-L}$, $\beta_1=L-2+\tfrac32 2^{-L}$, $k=L-2$, and $q=2^{L+1}$ (then $q\delta_l$, $q\nu_l$, $q\beta_1$ and $q\theta=2^L$ are integers). Choose $\eps=L^{-1/2}$ in the definition of $\kappa_l$, $\rho'=1/(500L^2)$, and keep all other definitions. The dependence on $L$ is as follows.

\begin{enumerate}
\item By Lemma~\ref{lem:lr}, $\Lambda_0=\tfrac83\eps^2+16(\eps^2+\eps\sqrt{\ln(1000L^2)/2})\le33$ for every $L\ge2$, so $e^{2\Lambda_0}\le e^{66}=:\Lambda$ is an absolute constant (any upper bound may be used for $\Lambda$, since it occurs only in upper bounds).
\item Put $\Gamma=C_1L^2$ with $C_1=4000\Lambda$. Section~\ref{sec:bad} needs $x=m^{-2^L}\le1/(4800L)$ and $\Gamma\ge4000\Lambda L^2$. The first holds for $L\ge4$ and $m\ge3$, since $3^{2^L}\ge4800L$ for $L\ge4$. The constant $\Gamma$ does not depend on $m$, and nothing else requires $m$ to be large in terms of $L$.
\item With $M=200\Lambda L$ and $c=(32M)^{-1/2}=\Theta(L^{-1/2})$ the arithmetic of Section~\ref{sec:final} does not depend on $L$ otherwise. $\Sigma\le C_0m^{q\sigma}$ with $C_0=2+(L-1)\sqrt{\Gamma}/\eps+1/(2c)=O(L^{5/2})$; $N=m^{q\sigma}\le\alpha^L$ and $T\le2\alpha^{2L}$ ($T$ is about $\alpha^{2L-1+\frac32 2^{-L}}$), so $\ln(NT)\le3L\ln\alpha+1$.
\item The other conditions on $m$ ($n_{l+1}\le n_l/4$, $n_{L-1}\ge8$, $\kappa_{L-1}\ge\delta$, $\delta\le1/4$, $\kappa_l\le1/4$, $m^q\ge3$) hold for $L\ge4$ and $m\ge3$: $\nu_l-\nu_{l+1}\ge1/4$ and $\nu_{L-1}=\delta_L-\delta_{L-1}\ge0.9$, so $n_{l+1}/n_l\le m^{-q/4}\le3^{-2^{L-1}}\le1/4$ and $n_{L-1}\ge3^{0.9\cdot2^{L+1}}\ge8$; further $\kappa_{L-1}/\delta=(\eps/(c\sqrt\Gamma))\,m^{q(\delta_L-\delta_{L-1})}\ge(1/(2L))\,3^{0.9\cdot2^{L+1}}\ge1$, because $\eps/(c\sqrt\Gamma)=\sqrt{32M}/(\sqrt{C_1}\,L^{3/2})=80/(\sqrt{4000}\,L)\ge1/(2L)$.
\end{enumerate}

\emph{Real base.} The base $m$ enters the batch lengths $c_i=m^{qi}$, $b_j=m^{q\beta_j}$ and the arm counts $n_l=m^{q\nu_l}$ only through integer exponents, so these are defined for every real $m\ge3$; we round them down, $c_i=\lfloor m^{qi}\rfloor$, $b_j=\lfloor m^{q\beta_j}\rfloor$, $n_l=\lfloor m^{q\nu_l}\rfloor$ for $0\le l\le L-1$ (so $N=n_0$ is rounded down too) and $n_L=2$, and keep the real definitions of $\kappa_l$, of the thresholds $S_j$ and of $\delta=c\,m^{-q\sigma}$. Since $q\nu_{L-1}=q-3$, we have $n_{L-1}\ge\lfloor3^{q-3}\rfloor\ge5\cdot10^{13}$; put $\eta_L=2/\lfloor3^{q-3}\rfloor\le10^{-13}$. Integrality of $m$ is used in the proof only to make these numbers integers, and every exact identity is used in one direction only and tolerates a factor $1+O(\eta_L)$: the ratio $b_j/n_{j-2}=m^{2q\delta_{j-1}}$ enters through inequalities in Lemma~\ref{lem:heavy} and in $T_0$ (the factor $1+3\eta_L$ is absorbed by the slack in the error budget), the swap lemma uses only the sizes $n_l$ and $n_{l+1}\le n_l/4$, which holds after rounding, and the remaining conditions are monotone in $m$. The hardness lies in $[m^q-1,\,m^q(1+2\eta_L)]$.

\begin{theorem}\label{thm:grow}
There are absolute constants $c_1,C_2>0$ such that for every integer $L\ge4$ and every real $m\ge3$, with $q=2^{L+1}$, $\alpha=m^q$ and $\Gamma=C_1L^2$: the batch structure above has hardness in $[\alpha-1,\alpha(1+2\eta_L)]$, $N\le\alpha^L$ and $T\le2\alpha^{2L}$; the random instance is supported on instances with $\Sigma\le C_2L^{5/2}m^{q\sigma}$; and every randomized algorithm has expected regret at least $c_1L^{-1/2}m^{q(L+1/2)}$ on it. Hence some instance has regret at least $c_1'L^{-3}\alpha^{2-\frac32 2^{-L}}\Sigma$.
\end{theorem}

\begin{corollary}\label{cor:grow}
There is an absolute constant $\alpha_0$ such that for every real $\alpha\ge\alpha_0$ there are an integer $L\le\log_2\ln\alpha$ and a batch structure of hardness in $[\alpha/2,\alpha]$ with $N\le\alpha^L$ and $T\le2\alpha^{2L}$, such that every randomized algorithm has regret at least
\[
c\,\alpha^2\,\Sigma\,L^{-3}\ \ge\ c\,\alpha^2\,\Sigma\,(\log_2\ln\alpha)^{-3}
\]
on some instance of the family, with an absolute constant $c>0$. The upper bound of~[1] on this structure is $O(\alpha^2\log(NT)\Sigma)$ with $\log(NT)=O(\log\alpha\,\log\log\alpha)$, so on this family the lower and upper bounds differ by a factor of order $(\log\alpha)(\log\log\alpha)^{O(1)}$.
\end{corollary}

\begin{proof}
The theorem is the list above. For the corollary let $\eta_L=2/\lfloor3^{q-3}\rfloor$ as above and let $L\ge4$ be the largest integer with $3^{2^{L+1}}(1+2\eta_L)\le\alpha$; put $q=2^{L+1}$ and $m=(\alpha/(1+2\eta_L))^{1/q}\ge3$. By maximality, $\alpha<9^{q}(1+2\eta_{L+1})\le9^q(1+2\eta_L)$, hence $m<9$ and $m^{-3}>1/729$. The hardness $h$ satisfies $h\le m^q(1+2\eta_L)=\alpha$ and $h\ge m^q-1\ge\alpha/2$. Because $q(L+\tfrac12)-q\sigma=2q-3$, Theorem~\ref{thm:grow} gives regret at least $c_1'L^{-3}(m^q)^2m^{-3}\Sigma\ge c\,\alpha^2\Sigma\,L^{-3}$, and $\ln\alpha\ge q\ln3$ gives $L\le\log_2\ln\alpha$.
\end{proof}

\section{A bottom level of many near-tied arms}\label{sec:near}

We replace the pair at the bottom of the chain by $M$ arms, one of which is slightly better than the others. This adds a factor $\sqrt{\ln M}$ to the lower bound. In this section $M$ is the number of arms in the last set $K_L$ (not the constant of Lemma~\ref{lem:pair} and Section~\ref{sec:final}).

\begin{theorem}\label{thm:near}
There are absolute constants $c_3,c'>0$ such that the following holds.
\begin{enumerate}
\item[(a)] For every integer $L\ge4$, every integer $m\ge3$, $\alpha=m^{2^{L+1}}$ and every integer $M\ge10^4$ with
\begin{equation}\label{eq:Mrange}
\ln M\ \le\ \frac{c'\,\alpha^2m^{-6}}{L^2\ln L}
\end{equation}
there are a batch structure of hardness exactly $\alpha$, with $N\le M\alpha^L$ arms and $T\le2M\alpha^{2L}$ rounds, and a family of instances such that every randomized algorithm has, on some instance of the family, expected regret at least
\begin{equation}\label{eq:near}
c_3\,m^{-3}L^{-2}(\ln L)^{-1/2}\,\alpha^2\,\sqrt{\ln M}\;\Sigma .
\end{equation}
\item[(b)] For every real $\alpha\ge3^{32}$ there are an integer $L$ with $4\le L\le\log_2\ln\alpha$ and a real $m\in[3,9)$ with $\alpha=m^{2^{L+1}}$, such that for every integer $M\ge10^4$ with~\eqref{eq:Mrange} the conclusion of (a) holds with a batch structure of hardness in $[\lfloor\alpha\rfloor,\alpha]$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:near}
Let $L\ge4$ be an integer, let $\alpha=m^{2^{L+1}}$, where $m\ge3$ is an integer or $m\in[3,9)$ is the real number of Theorem~\ref{thm:near}(b), and let $c'$ be the constant of Theorem~\ref{thm:near}.
\begin{enumerate}
\item[(i)] For $M=\lfloor\exp(c'\alpha^2m^{-6}/(L^2\ln L))\rfloor$ the structure of Theorem~\ref{thm:near} has $\log(NT)=O(\alpha^2)$, and every randomized algorithm has regret at least $c\,m^{-6}\alpha^3\Sigma/(L^3\ln L)$ on some instance of the family, with an absolute constant $c>0$. For $m<9$ this is at least $c''\alpha^3\Sigma/(L^3\ln L)$ with an absolute constant $c''>0$ and $L\le\log_2\ln\alpha$. In particular, no upper bound of the form $O(\alpha^2\Sigma+\Sigma\log(NT))$ holds uniformly over $N$, $T$ and all batch structures.
\item[(ii)] For every integer $M$ with $L\ln\alpha\le\ln M\le c'\alpha^2m^{-6}/(L^2\ln L)$ one has $\ln M\le\ln(NT)\le6\ln M$ on the structure of Theorem~\ref{thm:near}, and every randomized algorithm has regret at least $c\,m^{-3}L^{-2}(\ln L)^{-1/2}\alpha^2\sqrt{\log(NT)}\,\Sigma$ on some instance of the family, with an absolute constant $c>0$. For $m<9$ this is $\alpha^2\sqrt{\log(NT)}\,\Sigma$ divided by $O\big((\log\log\alpha)^2(\log\log\log\alpha)^{1/2}\big)$, while the upper bound of~[1] is $O(\alpha^2\log(NT)\Sigma)$.
\end{enumerate}
\end{corollary}

The statements concern the structures constructed below, which have at least $M\alpha^{L-3/2}$ arms; nothing is claimed for a fixed number of arms, and they are not statements about the minimax regret over all instances or over all batch structures.

\subsection{Construction and numbers}

Let $L\ge4$ be an integer and $m\ge3$ a real number. As in Section~\ref{sec:grow} take $\theta=1/2$, $q=2^{L+1}$ and $\alpha=m^q$, so that $\delta_l=l-\tfrac32+\tfrac32 2^{-l}$, $\sigma=\delta_L$, $\nu_l=\sigma-\delta_l$, $\beta_j=\sigma-\tfrac12+j-1$, and put
\[
\tau=m^{-q\sigma},\qquad x=m^{-q/2}=m^{-2^L}.
\]
The constants are
\[
\eps=(\ln(1000L^2))^{-1/2},\qquad \rho'=\frac1{500L^2},\qquad \Lambda=e^{27},\qquad \Gamma=4000\Lambda L^2,
\]
\[
G=800\Lambda,\qquad c=\frac{0.08}{\sqrt G},\qquad c'=4.4 .
\]
With $\ln(2/\rho')=\ln(1000L^2)=\eps^{-2}$, the constant of Lemma~\ref{lem:lr} is $\Lambda_0=\tfrac{56}3\eps^2+\tfrac{16}{\sqrt2}\le13.3$, so $e^{2\Lambda_0}\le\Lambda$, and $\Lambda$ is an absolute constant.

\paragraph{Batches.} The prelude batches are $c_i=\lfloor\alpha\rfloor^i$ for all $i\ge1$ with $\lfloor\alpha\rfloor^i\le b_1$; let $k$ be their number. They are followed by $b_j=\lfloor M m^{q\beta_j}\rfloor$, $1\le j\le L+2$.

\paragraph{Arms.} Let $n_l=\lfloor M m^{q\nu_l}\rfloor$ for $0\le l\le L-1$, $N=n_0$ and $n_L=M$. Draw a uniformly random chain $[N]=K_0\supset K_1\supset\dots\supset K_L$ with $|K_l|=n_l$ and a uniformly random arm $u\in K_L$. Level $l$ is $K_l\setminus K_{l+1}$ for $0\le l\le L-1$, and we write $R=K_L\setminus\{u\}$. Arms of level $0$ always give reward $0$; arms of level $l$, $1\le l\le L-1$, are Bernoulli$(1/2-\kappa_l)$ with $\kappa_l=\eps\,m^{-q\delta_l}/\sqrt\Gamma$ as before; the arms of $R$ are Bernoulli$(1/2)$, and $u$ is Bernoulli$(1/2+\delta')$ with
\[
\delta'=c\,\sqrt{\ln M}\;\tau .
\]
If $m$ is an integer, all exponents $q\beta_j$ and $q\nu_l$ are non-negative integers and nothing is rounded.

\paragraph{The range of $M$.} Since $\delta_L-\delta_{L-1}=1-\tfrac32 2^{-L}$ and $q\cdot\tfrac32 2^{-L}=3$, we have $\kappa_{L-1}/\tau=(\eps/\sqrt\Gamma)\,\alpha m^{-3}$. Hence $\delta'\le\kappa_{L-1}$ is equivalent to
\[
\ln M\le\frac{\eps^2}{c^2\,\Gamma}\,\alpha^2m^{-6}=\frac{31.25}{L^2\ln(1000L^2)}\,\alpha^2m^{-6}.
\]
The ratio $31.25\ln L/\ln(1000L^2)$ increases with $L$ and is at least $4.4$ at $L=4$. So~\eqref{eq:Mrange} implies
\begin{equation}\label{eq:gapsmall}
\delta'\le\kappa_{L-1}\le\kappa_l\le\tfrac18\qquad(1\le l\le L-1).
\end{equation}

\paragraph{Sizes and rounding.} All numbers $Mm^{q\beta_j}$ and $Mm^{q\nu_l}$ with $l\le L-1$ are at least $10^4\cdot3^{29}$, because $\beta_j>2$ and $q\nu_l\ge q\nu_{L-1}=q-3\ge29$. Rounding therefore changes each of them, and each quotient of two of them, by a factor in $[1-\eta,1+\eta]$ with $\eta=10^{-15}$. The exponents in~\eqref{eq:C2} do not involve $M$, so
\begin{equation}\label{eq:C2near}
b_j/n_{j-2}\le(1+\eta)\,m^{2q\delta_{j-1}}\qquad(2\le j\le L+1),
\end{equation}
with equality and $\eta=0$ for integer $m$. Since $\delta_{l+1}-\delta_l\ge1/4$, we have $n_{l+1}\le(1+\eta)m^{-q/4}n_l\le n_l/4$ for $l\le L-2$, and $n_L=M\le n_{L-1}/8$. So level $l$ has at least $3n_l/4$ arms for every $l\le L-1$. Consecutive batches $b_j$ grow by a factor at least $(1-\eta)3^{32}$, and $c_1+\dots+c_k\le1.01\,c_k\le1.01\,b_1$. Hence the number $P_0=c_1+\dots+c_k+b_1$ of pulls in the prelude and the first level batch and the number $t_j=P_0+b_2+\dots+b_j$ of pulls up to batch $j$ satisfy
\begin{equation}\label{eq:sizes}
P_0\le2.01\,b_1,\qquad \frac{P_0}{N-P_0}\le4x,\qquad t_j\le1.01\,b_j\quad(2\le j\le L+2),
\end{equation}
where the second bound uses $b_1/N\le(1+\eta)m^{-q/2}=(1+\eta)x$ and $x\le3^{-16}$. In particular $N\le M\alpha^\sigma\le M\alpha^L$, and $T=t_{L+2}\le1.01\,M\alpha^{\beta_{L+2}}\le2M\alpha^{2L}$, since $\beta_{L+2}=2L-1+\tfrac32 2^{-L}$. Also $N\ge M\alpha^{\sigma}-1\ge M\alpha^{L-3/2}$.

\paragraph{Hardness.} We have $k\ge1$ and $c_1/t_0=\lfloor\alpha\rfloor$. Further $c_{i+1}/(c_1+\dots+c_i)\le\lfloor\alpha\rfloor$, and $b_1/(c_1+\dots+c_k)<\lfloor\alpha\rfloor^{k+1}/\lfloor\alpha\rfloor^k=\lfloor\alpha\rfloor$ by the choice of $k$. Finally $t_j\ge c_1+b_j\ge\lfloor\alpha\rfloor+Mm^{q\beta_j}-1\ge Mm^{q\beta_j}$, so $b_{j+1}/t_j\le\alpha$. The hardness lies in $[\lfloor\alpha\rfloor,\alpha]$, and it equals $\alpha$ if $m$ is an integer.

\paragraph{The sum of inverse gaps.} The best arm is $u$. The arms of level $0$ contribute at most $2n_0\le2M\tau^{-1}$, those of level $l$ with $1\le l\le L-1$ at most $n_l/\kappa_l\le M\tau^{-1}\sqrt\Gamma/\eps$, and those of $R$ at most $M/\delta'=M\tau^{-1}/(c\sqrt{\ln M})$. Hence every instance of the family has
\begin{equation}\label{eq:SigmaNear}
\Sigma\le C_0\,M\tau^{-1},\qquad C_0=2+(L-1)\frac{\sqrt\Gamma}\eps+\frac1{c\sqrt{\ln M}}=O\big(L^2\sqrt{\ln L}\big).
\end{equation}

\paragraph{The regret scale.} Since $\beta_{L+2}-2\sigma=L+\tfrac12-\sigma=2-\tfrac32 2^{-L}$,
\begin{equation}\label{eq:scaleNear}
\delta'\,b_{L+2}\ \ge\ (1-\eta)\,c\sqrt{\ln M}\;\tau M\,m^{q\beta_{L+2}}\ =\ (1-\eta)\,c\sqrt{\ln M}\;\alpha^2m^{-3}\cdot M\tau^{-1}.
\end{equation}
The factor $M$ in $\Sigma$ and the factor $M$ in the last batch cancel, and the gain is the factor $\sqrt{\ln M}$ in the gap $\delta'$.

\subsection{The ladder with \texorpdfstring{$M$}{M} final arms}

By Yao's principle fix a deterministic algorithm. The conventions on histories are those before Lemma~\ref{lem:touched}; an instance is now $I=(\text{chain},u)$, and the prior is again invariant under all permutations of the arm names. The thresholds $S_j=\Gamma m^{2q\delta_{j-2}}$ and $Y_j$, the notions good$_j$, heavy$_i$ and irregular$_i$, the sets $\mathrm{bad}_r$, the numbers $X_r$ and the events $D_r$ are defined as in Sections~\ref{sec:good} and~\ref{sec:bad}, with the present $\eps$, $\rho'$, $\Lambda$, $\Gamma$ and $n_l$. As there, $\eps_r=8x+2(r-2)(\rho'+8\Lambda/\Gamma)$ and $\pi=2\sum_{r=2}^{L+1}\eps_r\le2L\eps_{L+1}$. Because $x\le3^{-2^L}\le1/(4800L)$, the computation at the end of Section~\ref{sec:bad} gives
\begin{equation}\label{eq:budget}
(2L+1)\,\eps_{L+1}\le0.03 .
\end{equation}
The lemmas of those sections are stated for the levels and the pair. The next lemma gives the version for the two final role sets $\{u\}$ and $R$.

\begin{lemma}\label{lem:nearladder}
For a role set $A$ write $|A|=1$ if $A=\{u\}$, $|A|=M-1$ if $A=R$, and $|A|=n_l$ if $A$ is a level $l\le L-1$ (an upper bound for its size).
\begin{enumerate}
\item[(i)] $\E|\mathrm{touched}\cap A|\le4x|A|$ for $A\in\{\{u\},R\}$, and $\E|\mathrm{touched}\cap\text{level }l|\le4x\,n_l$.
\item[(ii)] Let $2\le j\le L+1$ and $J=j-2$, and let $A$ be $\{u\}$, $R$ or a level $l\ge J$. For every arm $i$ and every history $h$ of the batches before batch $j$,
\begin{equation}\label{eq:Snear}
\frac{n_J}4\,P(i\in A,\ i\text{ good}_j,\ X_j\ge n_J/4,\ h)\le\Lambda\,|A|\,P(i\in\text{level }J,\ h)\le\Lambda\,|A|\,P(h).
\end{equation}
\item[(iii)] $\Pr(D_{L+2}^c)\le\pi$. Moreover, with unions over $2\le j\le L+1$,
\[
\Pr\Big(u\in\bigcup_{j}\mathrm{bad}_j;\ D_{L+2}\Big)\le\eps_{L+1},\qquad
\E\Big[\#\Big(R\cap\bigcup_{j}\mathrm{bad}_j\Big);\ D_{L+2}\Big]\le\eps_{L+1}(M-1).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) As in Lemma~\ref{lem:touched}, untouched arms are exchangeable given the history, so a fresh pull lands in $A$ with probability at most $|A|/(N-P_0)$, and there are at most $P_0$ fresh pulls. Now use~\eqref{eq:sizes}. The argument allows any adaptive prelude of any number of batches.

(ii) Let $i\in A(I)$ and let $w$ be an arm of level $J$ in $I$; let $I'$ be $I$ with the roles of $i$ and $w$ exchanged. The prior probabilities of $I$ and $I'$ are equal and only the likelihood factors of $i$ and $w$ change. For $j\ge3$ the means of the roles $u$, $R$ and level $l\ge J$ differ from $1/2$ by at most $\kappa_J\le1/8$, by~\eqref{eq:gapsmall}; this and the identity $S_j\kappa_J^2=\eps^2$ are all that the proof of Lemma~\ref{lem:lr}(i) uses. So for good$_j$ arms $i,w$ each of the two likelihood ratios is at most $e^{\Lambda_0}$, and $P_I(h)\le\Lambda P_{I'}(h)$. For $j=2$ good arms are untouched, carry no data, and the ratio is $1$. Given $(I',i)$, the arm $w$ is one of the at most $|A|$ arms of $A(I')$, so the map $(I,w)\mapsto(I',i)$ is at most $|A|$-to-one. Summing over the pairs $(I,w)$ with $i\in A(I)$ good$_j$, $X_j\ge n_J/4$ and $w$ good$_j$ of level $J$ gives~\eqref{eq:Snear}, as in Lemma~\ref{lem:swap}.

(iii) \emph{Heavy arms.} Let $3\le i\le L+1$. The indicator $F_a$ of the event that $a$ is heavy$_i$ is a function of $h_{i-2}$, and by~\eqref{eq:sizes} and~\eqref{eq:C2near}
\[
\sum_aF_a\le\frac{t_{i-1}}{S_i}\le\frac{1.01\,b_{i-1}}{\Gamma m^{2q\delta_{i-2}}}\le\frac{1.01(1+\eta)\,n_{i-3}}\Gamma\le\frac{2n_{i-3}}\Gamma .
\]
Multiplying~\eqref{eq:Snear} at stage $i-1$ (so $J=i-3$) by $F_a(h)$ and summing over $a$ and $h$ gives, for $A=\{u\}$, $A=R$ and $A$ a level $l\ge i-2$,
\[
\E\big[\#\{a\in A:\ a\text{ heavy}_i,\ a\text{ good}_{i-1}\};\ X_{i-1}\ge n_{i-3}/4\big]\le\frac{8\Lambda|A|}\Gamma .
\]

\emph{Irregular arms.} If an arm $a$ of level $\ge i-2$ or of $K_L$ is irregular$_i$, then $\max_{s\le S_i}|k_s-\E k_s|>\sqrt{S_i\ln(2/\rho')/2}$ for its own reward sequence, since $|\E k_s-s/2|\le S_i\kappa_{i-2}$. By Hoeffding's maximal inequality [3] this has probability at most $\rho'$. So $\E\,\#(\text{irregular}_i\cap A)\le\rho'|A|$.

\emph{Bad arms.} As in Lemma~\ref{lem:bad}, $\mathrm{bad}_r\subset\text{touched}\cup\bigcup_{i=3}^r(\text{irregular}_i\cup(\text{heavy}_i\cap\text{good}_{i-1}))$, and the event $\{X_{i-1}\ge n_{i-3}/4\}$ contains $D_r$ for $3\le i\le r$. Adding the three bounds,
\[
\E[\#(\mathrm{bad}_r\cap A);\ D_r]\le\big(4x+(r-2)(\rho'+8\Lambda/\Gamma)\big)|A|\le\eps_r|A|
\]
for $A=\{u\}$, $A=R$ and every level $l\ge r-2$. For $r=L+1$ the right side of the inclusion contains $\mathrm{bad}_j$ for all $j\le L+1$, and $D_{L+2}\subset D_{L+1}$; this gives the two displayed bounds. For the first claim, level $r-2$ has at least $3n_{r-2}/4$ arms, so $X_r<n_{r-2}/4$ forces more than $n_{r-2}/2$ bad$_r$ arms in this level. By Markov's inequality $\Pr(D_r\cap\{X_r<n_{r-2}/4\})\le2\eps_r$, and $D_{L+2}^c$ is the union of these events for $r=2,\dots,L+1$, as in Lemma~\ref{lem:first}.
\end{proof}

\subsection{Few pulls and fine arms}

Put $T_0=G\tau^{-2}$. For an arm $a$ let $s_a$ be its number of pulls before the last batch, that is, in the prelude and the batches $1,\dots,L+1$, and let $k_a$ be its number of ones among them. Its log-likelihood ratio of the role $u$ against the role $R$ is
\[
\lambda_a=k_a\ln(1+2\delta')+(s_a-k_a)\ln(1-2\delta').
\]
Call the arm $a$ \emph{fine} if $s_a\le T_0$ and $|\lambda_a|\le\tfrac14\ln M$. This is a function of the history $h_{L+1}$ only. Let $Y$ be the number of fine arms in $R$.

\begin{lemma}\label{lem:fine}
With $D=D_{L+2}$,
\[
\Pr(u\text{ not fine};\ D)\le\eps_{L+1}+0.02,\qquad \Pr(Y<M/4;\ D)\le2(\eps_{L+1}+0.02).
\]
\end{lemma}

\begin{proof}
\emph{Pulls.} Let $A=\{u\}$ or $A=R$. Multiplying~\eqref{eq:Snear} by the allocation $q_i^{(j)}(h)$ and summing over $i$ and $h$ gives
\[
\E\Big[\sum_{a\in A}q_a^{(j)}\mathbf 1\{a\text{ good}_j,\ X_j\ge n_{j-2}/4\}\Big]\le4\Lambda|A|\,\frac{b_j}{n_{j-2}}\le4\Lambda|A|(1+\eta)\,m^{2q\delta_{j-1}} .
\]
The numbers $m^{2q\delta_{j-1}}$ grow with $j$ by a factor at least $m^{q/2}\ge3^{16}$, and the last one, for $j=L+1$, is $\tau^{-2}$. So the sum of the right sides over $2\le j\le L+1$ is at most $8\Lambda|A|\tau^{-2}=0.01\,|A|\,T_0$. On $D$, an arm that is good$_j$ for all $2\le j\le L+1$ is untouched, and all its pulls before the last batch are counted on the left. By Markov's inequality, the expected number of arms $a\in A$ that are good at all stages and have $s_a>T_0$, on the event $D$, is at most $0.01|A|$.

\emph{Likelihood.} Let $a\in K_L$ and let $k_s$ be the number of ones among its first $s$ rewards. By Hoeffding's maximal inequality [3], with probability at least $0.99$ we have $|k_s-\E k_s|\le\sqrt{T_0\ln(200)/2}$ for all $s\le T_0$, and then $|k_s-s/2|\le s\delta'+\sqrt{T_0\ln(200)/2}$ for either role. Write $k_a=s_a/2+y$. Then
\[
\lambda_a=\frac{s_a}2\ln(1-4\delta'^2)+y\,\ln\frac{1+2\delta'}{1-2\delta'} ,
\]
and since $\delta'\le1/8$ the two logarithms are at most $4.27\,\delta'^2$ and $4.1\,\delta'$ in absolute value. Because $\delta'^2T_0=c^2G\ln M=0.08^2\ln M$, on this event an arm with $s_a\le T_0$ satisfies
\[
|\lambda_a|\le6.4\,\delta'^2T_0+6.9\,\delta'\sqrt{T_0}=6.4\cdot0.08^2\ln M+6.9\cdot0.08\sqrt{\ln M}\le\tfrac14\ln M ,
\]
where the last step holds for $\ln M\ge7$, hence for $M\ge10^4$. So the expected number of arms of $A$ that have $s_a\le T_0$ and $|\lambda_a|>\frac14\ln M$ is at most $0.01|A|$.

\emph{Conclusion.} An arm of $A$ that is not fine is bad at some stage, or good at all stages with $s_a>T_0$, or has $s_a\le T_0$ and $|\lambda_a|>\frac14\ln M$. With Lemma~\ref{lem:nearladder}(iii) the expected number of arms of $A$ that are not fine, on $D$, is at most $(\eps_{L+1}+0.02)|A|$. For $A=\{u\}$ this is the first claim. If $Y<M/4$, then more than $M-1-M/4\ge(M-1)/2$ arms of $R$ are not fine, and Markov's inequality gives the second claim.
\end{proof}

\subsection{The swap inside the last set}

\begin{lemma}\label{lem:nearswap}
For every arm $i$ and every history $h=h_{L+1}$ of positive probability,
\[
\Pr(u=i,\ i\text{ fine},\ Y\ge M/4\mid h)\le4M^{-1/2}\le0.04 .
\]
\end{lemma}

\begin{proof}
Let $I$ be an instance with $u(I)=i$ fine and $Y(I)\ge M/4$, and let $w\in K_L\setminus\{i\}$ be fine. Let $I'$ be $I$ with the roles of $i$ and $w$ exchanged, so $I'$ has the same chain and $u(I')=w$. The prior probabilities of $I$ and $I'$ are equal, and
\[
\frac{P_I(h)}{P_{I'}(h)}=e^{\lambda_i-\lambda_w}\le M^{1/2},
\]
since both arms are fine. For fixed $i$ the pair $(I,w)$ is determined by $I'$, because $w=u(I')$. Each $I$ has at least $M/4$ choices of $w$. Summing over all pairs $(I,w)$,
\[
\frac M4\,P(u=i,\ i\text{ fine},\ Y\ge M/4,\ h)\le M^{1/2}P(h),
\]
which is the claim for $M\ge10^4$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:near} and Corollary~\ref{cor:near}}

\begin{proof}[Proof of Theorem~\ref{thm:near}]
The allocation of the last batch is a function of $h=h_{L+1}$. At most one arm receives more than half of its pulls; call it $i^*(h)$ if it exists. By Lemmas~\ref{lem:nearswap}, \ref{lem:nearladder}(iii) and~\ref{lem:fine} and by~\eqref{eq:budget},
\begin{align*}
\Pr(u=i^*)&\le0.04+\Pr(D_{L+2}^c)+\Pr(u\text{ not fine};\ D_{L+2})+\Pr(Y<M/4;\ D_{L+2})\\
&\le0.04+2L\eps_{L+1}+3(\eps_{L+1}+0.02)=0.1+(2L+3)\eps_{L+1}\le0.16,
\end{align*}
because $(2L+3)/(2L+1)\le11/9$ for $L\ge4$. If $u\ne i^*$ or $i^*$ does not exist, at least $b_{L+2}/2$ pulls of the last batch go to arms other than $u$. Each of them has gap at least $\delta'$: the arms of $R$ have gap $\delta'$, those of level $l\ge1$ have gap $\kappa_l+\delta'$, and those of level $0$ have gap $1/2+\delta'$. The regret of the earlier batches is non-negative, so
\[
\E[\text{Regret}]\ge0.84\cdot\tfrac12\,\delta'\,b_{L+2}=0.42\,\delta'\,b_{L+2} .
\]
With~\eqref{eq:scaleNear} and~\eqref{eq:SigmaNear} the expected regret on the random instance is at least
\[
0.4\,c\,\sqrt{\ln M}\;\alpha^2m^{-3}\,M\tau^{-1}\ \ge\ \frac{0.4\,c}{C_0}\,m^{-3}\alpha^2\sqrt{\ln M}\;\Sigma(\nu)
\]
for every instance $\nu$ of the support. Since $c$ is an absolute constant and $C_0=O(L^2\sqrt{\ln L})$, some instance of the support has regret at least~\eqref{eq:near}. By Yao's principle this holds for every randomized algorithm. The hardness and the bounds on $N$ and $T$ were computed above. This proves (a), and the same conclusion for every real $m\ge3$ with hardness in $[\lfloor\alpha\rfloor,\alpha]$.

For (b), let $L$ be the largest integer with $3^{2^{L+1}}\le\alpha$ and put $m=\alpha^{1/q}$ with $q=2^{L+1}$. Then $L\ge4$ because $\alpha\ge3^{32}$, and $m\ge3$. By maximality $\alpha<3^{2q}=9^q$, so $m<9$. Finally $\ln\alpha\ge2^{L+1}\ln3$ gives $L\le\log_2\ln\alpha$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:near}]
By Theorem~\ref{thm:near}, $M\le N$ and
\[
\ln M\le\ln(NT)\le2\ln M+3L\ln\alpha+\ln2 .
\]
Also $\ln\alpha\ge2^{L+1}\ln3$ in all cases, so $L\le\log_2\ln\alpha$.

(i) The exponent $c'\alpha^2m^{-6}/(L^2\ln L)$ is at least $10$, since $\alpha^2m^{-6}=m^{2q-6}\ge3^{2^{L+2}-6}$. So $M\ge10^4$, the condition~\eqref{eq:Mrange} holds, and $\ln M\ge\frac12c'\alpha^2m^{-6}/(L^2\ln L)$. Inserting this into~\eqref{eq:near} gives a regret of at least
\[
c_3\sqrt{c'/2}\;\frac{m^{-3}\alpha^2}{L^2\sqrt{\ln L}}\cdot\frac{\alpha\,m^{-3}}{L\sqrt{\ln L}}\;\Sigma=c\,\frac{m^{-6}\alpha^3}{L^3\ln L}\,\Sigma .
\]
Since $\ln M=O(\alpha^2)$ and $L\ln\alpha=O(\alpha^2)$, we have $\log(NT)=O(\alpha^2)$. For $m<9$ the factor $m^{-6}$ is at least $9^{-6}$. For the last claim take $m=3$ and $L\to\infty$: then $\alpha^2\Sigma+\Sigma\log(NT)=O(\alpha^2\Sigma)$, whereas the regret on some instance is at least $c''\alpha^3\Sigma/(L^3\ln L)$, and $\alpha/(L^3\ln L)\to\infty$.

(ii) Since $\ln M\ge L\ln\alpha\ge4\cdot32\ln3$, we have $M\ge10^4$ and $\ln(NT)\le5\ln M+\ln2\le6\ln M$. Hence $\sqrt{\ln M}\ge\sqrt{\ln(NT)/6}$ in~\eqref{eq:near}. For $m<9$ the factor $m^{-3}$ is at least $1/729$, and $L\le\log_2\ln\alpha$ gives the stated form.
\end{proof}

\section{An upper bound below the product \texorpdfstring{$\alpha^2\log(NT)\,\Sigma$}{alpha\textasciicircum 2 log(NT) Sigma}}\label{sec:upper}

The upper bound of~[1] contains the product $\alpha^2\log(NT)$. This section gives an algorithm for which, on structures with few long batches, the factor $\log(NT)$ next to $\alpha^2$ is replaced by its square root, up to a factor logarithmic in $\alpha\log(NT)$. The algorithm needs an upper bound $H$ on $\Sigma$ as input.

\subsection{Setting and statement}

There are $N\ge2$ arms with rewards in $[0,1]$ and means $\mu_i$ fixed in advance (an oblivious instance), and a unique best arm, denoted $*$, so $\Delta_i=\mu_*-\mu_i>0$ for $i\ne *$. The batch lengths and the horizon $T$ are known, and $\alpha\ge1$ is the hardness of the batch structure (with $t_0=1$). Regret means expected pseudo-regret, the expected sum of the gaps of the pulled arms. The learner also knows a number
\[
H\ \ge\ \max\{N,\Sigma\}.
\]
Gaps are at most $1$, so $\Sigma\ge N-1$, and for example $H=2\Sigma$ is allowed. If $T<N$, pulling every arm at most once gives regret at most $\Sigma$; from here on $T\ge N$. The notation of this section is independent of the notation of the lower bound sections.

\paragraph{Blocks.} Consecutive batches are merged into blocks. Block $1$ consists of the batches up to the first time $t\ge N$. Afterwards a block is closed as soon as it has at least twice the length of the previous block; the last block may be unfinished. In this section $b_1,\dots,b_B$ denote the lengths of the \emph{blocks} and $t_j=b_1+\dots+b_j$ the time at the end of block $j$. The allocation of a whole block is fixed before the block starts, so it uses only feedback of earlier batches.

\paragraph{Parameters.} Put
\[
a=6\alpha,\qquad a_j=\frac{b_j}{b_{j-1}}\ (2\le j\le B),\qquad \Xi=2\ln(NT).
\]
An index $j\ge2$ is a \emph{long jump} if $a_j>\sqrt{2a}$. Let
\begin{gather*}
s=\min\Big\{\#\{2\le j\le B:\ a_j>\sqrt{2a}\},\ 1+\frac{\ln(16\,\Xi H^2)}{\ln(2a)}\Big\},\\
\zeta=(s+2)\ln(a\Xi),\qquad G=256\,a^2H^2\zeta,
\end{gather*}
let $J$ be the largest index such that $b_1,\dots,b_J\le G$ (we show $b_1\le G$ below), and
\[
\bar\kappa=\sum_{2\le j\le J}\frac{a_j}{a}.
\]
All these numbers are computed from $H$, $N$, $T$ and the batch lengths.

\begin{theorem}\label{thm:upper}
There are an algorithm with input $H$, $N$, $T$ and the batch lengths, and an absolute constant $C$, such that for every instance with rewards in $[0,1]$, a unique best arm and $\max\{N,\Sigma\}\le H$ the regret is at most
\[
\big[3\alpha+64\,a\,\Xi+182\,a^2\bar\kappa\sqrt{\zeta\,\Xi}+620\big]H+1
\ \le\ C\Big[\bar\kappa\,\alpha^2\sqrt{\zeta\log(NT)}+\alpha\log(NT)\Big]H .
\]
If $k$ is the number of batches longer than $N$, then $s\le k$ and $\bar\kappa\le k+\dfrac{2+\log_2(G/N)}{2\alpha}$.
\end{theorem}

\begin{corollary}\label{cor:upper}
\begin{enumerate}
\item[(i)] \emph{Bounded $\bar\kappa$ and $s$.} If $\bar\kappa$ and $s$ are bounded by a constant, for instance if at most a constant number of batches is longer than $N$ and $\alpha\ge\log(G/N)$, then the regret is at most
\[
C'\Big[\alpha^2\sqrt{\log(NT)\,\log(\alpha\log(NT))}+\alpha\log(NT)\Big]H,
\]
where $C'$ depends on that constant only. The second term is absorbed by the first when $\alpha\ge\sqrt{\log(NT)}$.
\item[(ii)] \emph{The needle structures of Section~\ref{sec:near}.} Consider these structures with $L$ hidden levels, base $m\in[3,9)$ and $M$ arms in the last set, where $\alpha\ge\alpha_0$ and $L\ln\alpha\le\ln M\le c'\alpha^2m^{-6}/(L^2\ln L)$. Every instance of the family has a unique best arm and $\Sigma\le C_0N$ with $C_0=O(L^2\sqrt{\ln L})$. With $H=C_0N$ the regret of the algorithm is at most
\[
\alpha^2\sqrt{\log(NT)}\;H\cdot\sqrt{\ln\alpha}\,(\log\log\alpha)^{O(1)}
\]
on every instance with a unique best arm and $\Sigma\le H$, and every randomized algorithm has regret at least $\alpha^2\sqrt{\log(NT)}\,H\,(\log\log\alpha)^{-O(1)}$ on some such instance. So on these structures the minimax regret over the instances with a unique best arm and $\Sigma\le H$ is $\alpha^2\sqrt{\log(NT)}\,H$ up to a factor $\sqrt{\ln\alpha}\,(\log\log\alpha)^{O(1)}$.
\item[(iii)] \emph{Choice in advance.} The coefficients
\[
X=\bar\kappa\,\alpha^2\sqrt{\zeta\log(NT)}+\alpha\log(NT)\qquad\text{and}\qquad \alpha^2\log(NT)
\]
are computed from $H$, $N$, $T$ and the batch lengths. One may therefore choose in advance, by the smaller coefficient, between the algorithm of Theorem~\ref{thm:upper} and the algorithm of~[1]. On every instance as in Theorem~\ref{thm:upper} the chosen algorithm has regret at most $C\min\{X,\ \alpha^2\log(NT)\}\,H$ with an absolute constant $C$.
\end{enumerate}
\end{corollary}

\begin{remark}
The bound is for known batch lengths, known $T$, known $H$ and a unique best arm, and it scales with the known $H$, not with $\Sigma$. When there are many long batches, $\bar\kappa$ grows with their number and the bound can be weaker than that of~[1]. The constants are not optimized.
\end{remark}

\subsection{The algorithm}

The rewards of an arm are regarded as an i.i.d.\ sequence that is revealed in the order of its pulls. Inside a block the pulls are made in the order in which they are listed below, so the main samples of an arm in a block are consecutive samples of that arm. The algorithm keeps \emph{safe sets} $\mathcal A_j$ and smaller \emph{main sets} $\mathcal K_j\subset\mathcal A_j$ with $|\mathcal K_j|\le m_j$, where
\[
m_1=N,\qquad m_j=\min\{m_{j-1},\ \lceil G/b_j\rceil\}\quad(2\le j\le J).
\]

\paragraph{Block $1$.} The pulls are split evenly, $\mathcal K_1=\mathcal A_1=[N]$ and $c_1=p_1=\lfloor b_1/N\rfloor$. The main samples of block $1$ are the first $p_1$ samples of each arm.

\paragraph{Safe set after block $j$.} Let $\hat\mu_i$ be the empirical mean and $n_i$ the number of all samples of arm $i$ so far. Put
\[
\mathcal A_{j+1}=\Big\{i\in\mathcal A_j:\ \hat\mu_i+\sqrt{\Xi/n_i}\ \ge\ \max_{k\in\mathcal A_j}\big(\hat\mu_k-\sqrt{\Xi/n_k}\big)\Big\}.
\]
This set is never empty.

\paragraph{Main set after block $j<J$.} Let $x_i$ be the mean of the $p_j$ main samples of arm $i\in\mathcal K_j$ in block $j$ only, and
\[
\mathcal K'=\Big\{i\in\mathcal K_j\cap\mathcal A_{j+1}:\ x_i\ \ge\ \max_{k\in\mathcal K_j}x_k-2\sqrt{\Xi/p_j}\Big\}.
\]
Then $\mathcal K_{j+1}$ consists of the $m_{j+1}$ arms of $\mathcal K'$ with the largest $x_i$ (all of $\mathcal K'$ if it has fewer arms, and one arbitrary arm of $\mathcal A_{j+1}$ if $\mathcal K'$ is empty).

\paragraph{Block $j\ge2$.}
\begin{enumerate}
\item[(a)] \emph{Safe pulls.} Every arm of $\mathcal A_j$ is topped up to $c_j$ samples in total, where
\[
c_j=\max\Big\{c_{j-1},\ \Big\lfloor\min\Big\{\frac{b_j}{4|\mathcal A_j|},\ 4a\,c_{j-1}\Big\}\Big\rfloor\Big\}.
\]
\item[(b)] \emph{Other pulls, $j\le J$.} Every arm of $\mathcal K_j$ gets $p_j=\lfloor b_j/(2|\mathcal K_j|)\rfloor$ main pulls, and the rest of the block is split evenly over $\mathcal K_j$.
\item[(c)] \emph{Other pulls, $j>J$.} The rest of the block goes to a leader $\ell$. This is the arm of $\mathcal K_J$ with the largest mean $x_i$ of the main samples of block $J$, if it lies in $\mathcal A_j$, and an arbitrary arm of $\mathcal A_j$ otherwise.
\end{enumerate}

The difference from successive elimination is the fixed size $m_j$, of order $a^2H^2\zeta/b_j$, of the main set.

\subsection{Numbers}

\begin{enumerate}
\item[(N1)] $\Xi\ge2\ln4>2.77$ and $a\Xi\ge12\ln4>16.6$, since $T\ge N\ge2$ and $\alpha\ge1$.
\item[(N2)] $N\le b_1\le2\alpha N$: before the last batch of block $1$ the time is less than $N$, and that batch has length at most $\alpha N$. Hence $Nb_1\le2\alpha N^2\le G$; in particular $b_1\le G$ and $J\ge1$.
\item[(N3)] $b_j\ge2b_{j-1}$ for $2\le j<B$, so $t_{j-1}\le2b_{j-1}$ for $2\le j\le B$. Before the last batch of block $j\ge2$ the block has length less than $2b_{j-1}$, so at most $4b_{j-1}$ rounds have passed, and $b_j\le2b_{j-1}+4\alpha b_{j-1}\le a\,b_{j-1}$. Thus $a_j\le a$.
\item[(N4)] $B\le2+\log_2T\le2\,\Xi$.
\item[(N5)] For $j\le J$ we have $m_j\le2G/b_j$: for $j=1$ by (N2), and for $j\ge2$ because $G/b_j\ge1$.
\item[(N6)] For $j\le J$ with $j<B$ we have $p_j\ge b_j^2/(8G)$. For $j\ge2$ this holds because $b_j\ge2N\ge2|\mathcal K_j|$, so $p_j\ge b_j/(4m_j)$, and by (N5). For $j=1$, $p_1\ge b_1/(2N)\ge b_1^2/(2G)$ by (N2).
\item[(N7)] The pulls fit into the block. If $c_j>c_{j-1}$ then $c_j\le b_j/(4|\mathcal A_j|)$, and if $c_j=c_{j-1}$ there are no safe pulls, so the safe pulls use at most $b_j/4$. The main pulls use at most $b_j/2$. All pulls of block $j$ go to arms of $\mathcal A_j$.
\end{enumerate}

\paragraph{The bounds on $s$ and $\bar\kappa$.} A block $j\ge2$ without a batch longer than $N$ has $b_j\le2b_{j-1}+N\le3b_{j-1}$. So $a_j\le3<\sqrt{12\alpha}=\sqrt{2a}$, the index $j$ is not a long jump, and $a_j/a\le1/(2\alpha)$. This gives $s\le k$. Every other block contributes at most $1$ to $\bar\kappa$. Since $2^{J-2}N\le b_{J-1}\le G$ for $J\ge2$, there are at most $1+\log_2(G/N)$ indices $2\le j\le J$. This gives the bound on $\bar\kappa$.

\subsection{Two events}

\paragraph{The event $E_1$.} For every arm and every window of $n\ge1$ consecutive samples among its first $T$ samples, the mean of the window is within $\sqrt{\Xi/n}$ of the mean of the arm. There are at most $NT^2$ windows, so by Hoeffding's inequality [3]
\[
\Pr(E_1^c)\le2NT^2e^{-2\Xi}=2NT^2(NT)^{-4}\le1/T.
\]
On $E_1$ we have $*\in\mathcal A_j$ for all $j$, since $\hat\mu_*+\sqrt{\Xi/n_*}\ge\mu_*\ge\mu_k\ge\hat\mu_k-\sqrt{\Xi/n_k}$. Moreover, after block $j$ every arm of $\mathcal A_j$ has at least $c_j$ samples, and comparing $i$ with $*$ gives
\begin{equation}\label{eq:safe}
\Delta_i\le4\sqrt{\Xi/c_j}\qquad\text{for every }i\in\mathcal A_{j+1}.
\end{equation}

\paragraph{The event $E_2$.} For $j\le J$, $j<B$, let $U_j=\{i\in\mathcal K_j:\ |x_i-\mu_i|>\sqrt{\zeta/p_j}\}$. Let $E_2$ be the event that
\begin{itemize}
\item for every $j<J$: $*\notin U_j$, and $|U_j|<m_{j+1}/2$ if $m_{j+1}<m_j$;
\item if $J<B$: $U_J=\emptyset$.
\end{itemize}

\begin{lemma}\label{lem:E2}
$\Pr(E_2^c)\le20\,a\,\Xi\,e^{-2\zeta}=20\,a\,\Xi\,(a\Xi)^{-2s-4}$.
\end{lemma}

\begin{proof}
Given the feedback before block $j$, the set $\mathcal K_j$ and the number $p_j$ are fixed and the main samples of block $j$ are fresh. By Hoeffding's inequality each arm of $\mathcal K_j$ is in $U_j$ with probability at most $2e^{-2\zeta}$. If $j<J$ and $m_{j+1}<m_j$, then $m_{j+1}\ge G/b_{j+1}\ge G/(ab_j)\ge m_j/(2a)$ by (N3) and (N5), so Markov's inequality gives
\[
\Pr(|U_j|\ge m_{j+1}/2)\le\frac{2\cdot m_j\cdot2e^{-2\zeta}}{m_{j+1}}\le8a\,e^{-2\zeta}.
\]
If $J<B$, then $b_{J+1}>G$, hence $b_J>G/a$ and $m_J\le2G/b_J\le2a$, so $\Pr(U_J\ne\emptyset)\le4a\,e^{-2\zeta}$. Each block thus contributes at most $(2+8a)e^{-2\zeta}\le10a\,e^{-2\zeta}$, and there are at most $2\,\Xi$ blocks by (N4). Finally $e^{-2\zeta}=(a\Xi)^{-2s-4}$ by the definition of $\zeta$.
\end{proof}

\subsection{The best arm is kept}

\begin{lemma}[The best arm is kept]\label{lem:claimA}
On $E_1\cap E_2$ we have $*\in\mathcal K_j$ for all $j\le J$, and if $J<B$ then $\ell=*$ in all blocks $j>J$.
\end{lemma}

\begin{proof}
We use that for every $h>0$ at most $Hh$ arms have $0<\Delta_i\le h$, since each of them contributes at least $1/h$ to $\Sigma\le H$.

\emph{Main sets.} Clearly $*\in\mathcal K_1$. Let $*\in\mathcal K_j$ with $j<J$. On $E_1$ we have $*\in\mathcal A_{j+1}$, and $x_*\ge\mu_*-\sqrt{\Xi/p_j}\ge\max_kx_k-2\sqrt{\Xi/p_j}$, so $*\in\mathcal K'$. If $m_{j+1}=m_j$, then $|\mathcal K'|\le m_{j+1}$ and no arm of $\mathcal K'$ is cut. Let $m_{j+1}<m_j$ and suppose that $*$ is cut. Then $m_{j+1}$ arms $i\ne*$ of $\mathcal K_j$ have $x_i\ge x_*$. Those outside $U_j$ satisfy, since $*\notin U_j$,
\[
\Delta_i\le h:=2\sqrt{\zeta/p_j}.
\]
By (N6), $b_{j+1}\le ab_j$ and $\sqrt G=16\,aH\sqrt\zeta$, their number is at most
\[
Hh\le\frac{2H\sqrt{8G\zeta}}{b_j}\le\frac{2\sqrt8\,aH\sqrt{G\zeta}}{b_{j+1}}=\frac{2\sqrt8}{16}\cdot\frac{G}{b_{j+1}}<\frac{m_{j+1}}2 .
\]
Together with $|U_j|<m_{j+1}/2$ these are fewer than $m_{j+1}$ arms, a contradiction. Hence $*\in\mathcal K_{j+1}$.

\emph{Leader.} Let $J<B$. Then $b_J>G/a$, so $p_J\ge G/(8a^2)=32H^2\zeta$ by (N6). Since $U_J=\emptyset$, an arm $i\ne*$ of $\mathcal K_J$ with $x_i\ge x_*$ would satisfy $\Delta_i\le2\sqrt{\zeta/p_J}<1/H$, while $\Delta_i\ge1/\Sigma\ge1/H$. So $*$ has the strictly largest mean $x_i$ in $\mathcal K_J$, and it lies in every $\mathcal A_j$ on $E_1$. Hence $\ell=*$.
\end{proof}

\subsection{Regret}

\paragraph{Block $1$.} Each arm gets at most $b_1/N+1\le3\alpha$ pulls, and $\Delta_i\le1/\Delta_i$. The cost is at most $3\alpha\Sigma\le3\alpha H$ on every outcome.

\paragraph{Regret on $E_1\cap E_2$.} \emph{Safe pulls.} An arm $i\ne*$ of $\mathcal A_j$, $j\ge2$, has $c_{j-1}\le16\,\Xi/\Delta_i^2$ by~\eqref{eq:safe}, so $c_j\le4a\,c_{j-1}\le64\,a\,\Xi/\Delta_i^2$. The number of safe pulls of arm $i$ over all blocks is at most its last target $c_j$. The total cost is at most $64\,a\,\Xi\,\Sigma\le64\,a\,\Xi\,H$.

\emph{Other pulls up to block $J$.} In block $j+1\le J$ they go to $\mathcal K_{j+1}$. By Lemma~\ref{lem:claimA} we have $*\in\mathcal K_j$ and $\mathcal K'\ne\emptyset$, so on $E_1$ every $i\in\mathcal K_{j+1}$ has $\Delta_i\le4\sqrt{\Xi/p_j}\le4\sqrt{8G\,\Xi}/b_j$. The cost is at most
\[
b_{j+1}\cdot\frac{4\sqrt{8G\,\Xi}}{b_j}=64\sqrt8\,a\,a_{j+1}\sqrt{\zeta\,\Xi}\,H\le182\,a\,a_{j+1}\sqrt{\zeta\,\Xi}\,H .
\]
The sum over $j+1=2,\dots,J$ is at most $182\,a^2\bar\kappa\sqrt{\zeta\,\Xi}\,H$.

\emph{Other pulls after block $J$.} They all go to $\ell=*$ and cost nothing.

\paragraph{Regret on $E_1\setminus E_2$.} Block $1$ is covered above. Let $j\ge2$. All pulls of block $j$ go to arms of $\mathcal A_j$, so by~\eqref{eq:safe} block $j$ costs at most $4b_j\sqrt{\Xi/c_{j-1}}$, and nothing if $\mathcal A_j=\{*\}$. Put
\[
y_j=\frac{b_j^2\,\Xi}{H^2c_j}.
\]
Then the cost of block $j$ is at most $4a_jH\sqrt{y_{j-1}}$. By $c_1\ge b_1/(2N)$ and (N2), $y_1\le2Nb_1\Xi/H^2\le4\alpha\,\Xi\le a\,\Xi$.

Let $\mathcal A_j\ne\{*\}$. Since $*\in\mathcal A_j$, there is an arm $i\ne*$ in $\mathcal A_j$, and $1/H\le\Delta_i\le4\sqrt{\Xi/c_{j-1}}$. Hence $4H\sqrt{\Xi/c_{j-1}}\ge1$, and
\[
|\mathcal A_j|\le1+4H\sqrt{\Xi/c_{j-1}}\le8H\sqrt{\Xi/c_{j-1}}=\frac{8H^2\sqrt{y_{j-1}}}{b_{j-1}} .
\]
Moreover $c_j\ge\frac12\min\{b_j/(4|\mathcal A_j|),\,4a\,c_{j-1}\}$. If the minimum is at least $1$ this follows from $\lfloor z\rfloor\ge z/2$ for $z\ge1$, and otherwise from $c_j\ge c_1\ge1$. So one of two cases holds.
\begin{enumerate}
\item[(1)] $c_j\ge b_j/(8|\mathcal A_j|)\ge b_jb_{j-1}/(64H^2\sqrt{y_{j-1}})$. Then $y_j\le64\,a_j\Xi\sqrt{y_{j-1}}\le64\,a\,\Xi\sqrt{y_{j-1}}$.
\item[(2)] $c_j\ge2a\,c_{j-1}$. Then $y_j\le\dfrac{a_j^2}{2a}\,y_{j-1}$. The factor is at most $1$ if $j$ is not a long jump, and at most $a$ otherwise.
\end{enumerate}
Let $s_j$ be the number of long jumps $i\le j$ at which case (2) holds. Case (2) multiplies $c$ by at least $2a$, the $c_j$ do not decrease, $c_1\ge1$, and $c_{j-1}\le16\,\Xi H^2$ as long as $\mathcal A_j\ne\{*\}$. So case (2) occurs at most $1+\ln(16\,\Xi H^2)/\ln(2a)$ times while $\mathcal A_j\ne\{*\}$, and therefore $s_j\le s$. By induction
\[
y_j\le(64\,a\,\Xi)^2a^{s_j}\le(64\,a\,\Xi)^2a^{s}\qquad\text{as long as }\mathcal A_j\ne\{*\}:
\]
the bound holds for $y_1$; in case (1), $y_j\le64\,a\,\Xi\cdot64\,a\,\Xi\,a^{s_{j-1}/2}$; and case (2) is clear. The sets $\mathcal A_j$ are nested, so if block $j$ has positive cost, the bound applies to $y_{j-1}$. With at most $2\,\Xi$ blocks and $a_j\le a$, the blocks $j\ge2$ cost together at most
\[
2\,\Xi\cdot4aH\cdot64\,a\,\Xi\,a^{s/2}=512\,a^2\Xi^2a^{s/2}H
\]
on every outcome in $E_1$. By Lemma~\ref{lem:E2} the contribution to the regret is at most
\[
20\,a\,\Xi\,(a\Xi)^{-2s-4}\cdot512\,a^2\Xi^2a^{s/2}H=10240\,a^3\Xi^3a^{s/2}(a\Xi)^{-2s-4}H\le\frac{10240}{a\Xi}\,H\le620\,H,
\]
where the last step uses $a\Xi\ge12\ln4$ from (N1).

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:upper}]
Outside $E_1$ the regret is at most $T$, and this event has probability at most $1/T$, so it contributes at most $1$. Adding the contributions gives the explicit bound. The second form follows from $a=6\alpha$, $\Xi=2\ln(NT)$, $\alpha\ge1$, $\ln(NT)\ge\ln4$ and $H\ge1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:upper}]
(i) If $s$ is bounded, then $\zeta=O(\ln(a\Xi))=O(\log(\alpha\log(NT)))$, and Theorem~\ref{thm:upper} gives the bound. In the example, $s\le k$ and $\bar\kappa\le k+(2+\log_2(G/N))/(2\alpha)$ are bounded. If $\alpha\ge\sqrt{\log(NT)}$, then $\alpha\log(NT)\le\alpha^2\sqrt{\log(NT)}$.

(ii) In these structures fewer than $N$ rounds pass before the first batch that is longer than $N$, and the prelude and the batches up to this one form block $1$. Each of the remaining $L$ batches is longer than the previous one by a factor of order $\alpha$ and is a block of its own. Hence $\bar\kappa\le L$ and $s\le L$, where $L\le\log_2\ln\alpha$. Moreover $\Sigma\le C_0N$ also after rounding: level $0$ has $N-n_1$ arms and contributes at most $2(N-n_1)$, the other arms contribute at most $(C_0-2)M\tau^{-1}\le(C_0-2)(N+1)$ by the computation before~\eqref{eq:SigmaNear}, and $n_1\ge n_{L-1}\ge C_0$. The number of arms is at most $M\alpha^L$ and the horizon at most $2M\alpha^{2L}$, so $L\ln\alpha\le\ln M$ gives $\ln M=\Theta(\log(NT))$, and the upper limit on $\ln M$ gives $\log(NT)=O(\alpha^2)$. Therefore $\zeta\le(L+2)\ln(a\Xi)=O(L\ln\alpha)$ and $\alpha\log(NT)=O(\alpha^2\sqrt{\log(NT)})$, and Theorem~\ref{thm:upper} with $H=C_0N$ gives the upper bound. For the lower bound, Section~\ref{sec:near} gives for every randomized algorithm an instance of the family with regret at least $c\,\alpha^2\sqrt{\ln M}\,\Sigma/(L^2\sqrt{\ln L})$, where $c>0$ is an absolute constant because $m<9$. Here $\Sigma\ge N-1\ge N/2=H/(2C_0)$, and $C_0=O(L^2\sqrt{\ln L})$ is at most a power of $\log\log\alpha$.

(iii) The regret of the algorithm of~[1] is $O(\alpha^2\log(NT)\,\Sigma)$ and $\Sigma\le H$. Together with Theorem~\ref{thm:upper} this gives the claim, since the choice uses only known numbers.
\end{proof}

\begin{remark}
The square root arises as follows. Since $\Sigma\le H$ bounds the number of arms that can be nearly tied with the best arm, the accuracy $\sqrt{\zeta/p_j}$, without $\log(NT)$ except inside a logarithm, suffices to fix the size of the main set. The quantity $\log(NT)$ enters the product with $\alpha^2$ only once, through the few arms that are kept although their gap is as large as order $\sqrt{\Xi/p_j}$.
\end{remark}

\section{Discussion}

The upper bound of~[1] has exponent $2$, so Theorem~\ref{thm:main} and Corollary~\ref{cor:eta} show that on this family the exponent of $\alpha$ lies between $2-\eta$ and $2$. In Theorem~\ref{thm:main} the constants and the range $m\ge m_0$ depend on $L$ and $\theta$; Section~\ref{sec:grow} makes the dependence explicit and lets $L$ grow, which gives regret $c\,\alpha^2\Sigma(\log_2\ln\alpha)^{-3}$ for every large real $\alpha$ on a family with $N,T\le\alpha^{O(\log\log\alpha)}$, so that the lower bound and the upper bound of~[1] differ by a factor $(\log\alpha)(\log\log\alpha)^{O(1)}$ on this family. In particular the exponent $2$ of $\alpha$ in the upper bound of~[1] cannot be lowered to $2-c$, for any $c>0$, in a bound that depends on $N$ and $T$ only through polylogarithmic factors. The statement is for one batch structure per value of $\alpha$ and a family of instances; it is not a statement about the minimax regret over all instances, and it does not settle the question of~[1] for all batch structures. The threshold constant $\Gamma$ that controls the number of heavily pulled arms does not depend on $m$, so no logarithmic factor in $\alpha$ is lost in the bound on $\Sigma$. It is open whether the polylogarithmic loss can be removed and whether a single family serves all $\alpha$ at once. The lower bounds of Section~\ref{sec:near} concern structures with at least $M\alpha^{L-3/2}$ arms, and nothing is claimed there for a fixed number of arms. The algorithm of Section~\ref{sec:upper} needs the horizon, the batch lengths and an upper bound $H$ on $\max\{N,\Sigma\}$, and with many long batches its bound can be weaker than that of~[1].

The expected number of pulls on the pair in a batch is not bounded by a constant multiple of $b_j/n_{j-2}$ for $L\ge3$, since a learner may probe a random subset of arms heavily and then concentrate later batches inside it; the proof therefore bounds the probability of the number of pulls (Lemma~\ref{lem:pair}) and uses a stopped history in the last step.

\section*{Use of AI}

The author chose the problems and is responsible for the content.

\end{document}